\documentclass[11pt,a4paper]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{array}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{xurl}
\usepackage[hidelinks]{hyperref}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\K}{\mathbb{K}}
\newcommand{\RP}{\mathbb{RP}}
\newcommand{\G}{\mathcal{G}}
\newcommand{\Pset}{\mathcal{P}}
\newcommand{\Nset}{\mathcal{N}}
\newcommand{\Q}{\mathcal{Q}}
\newcommand{\SBS}{\mathrm{SBS}}
\newcommand{\Ttwo}{\mathcal{T}_2}
\newcommand{\us}{\_\allowbreak}
\DeclareRobustCommand{\code}[1]{\ifmmode\text{\small\texttt{#1}}\else{\small\texttt{#1}}\fi}

\title{\textbf{Euler-Characteristic Nimber Classification and Wild Order-$16$ Mis\`{e}re Quotient of Surface Brussels Sprouts}}

\author{AI-Generated Preprint (Google Gemini \& Lean 4)\\[2pt]\small Sponsored by Ashish Bora}
\date{\today}

\begin{document}
\maketitle

\begin{abstract}
We determine the exact Sprague--Grundy nimber theory under Normal play and the exact Plambeck--Siegel Mis\`{e}re quotient structure for combinatorial $(1,1)$-Brussels Sprouts played on arbitrary compact connected surfaces $S$ without boundary---orientable surfaces $S_g$ of genus $g \ge 0$ ($\chi(S_g) = 2 - 2g$) and non-orientable surfaces $N_h$ of crosscap number $h \ge 1$ ($\chi(N_h) = 2 - h$). Working in the combinatorial surface-face transition model (in which each face is encoded by its surface type $\tau \in \{S_g, N_h\}$ and positive boundary arm multiset $(a_1,\dots,a_b)$ with $A = \sum a_i$ and $b \ge 1$, linked to embedded diagrams via the classical classification of compact surfaces), we establish four main theorems:
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item \emph{Universal Normal-Play Euler-Characteristic Parity Classification:} Every legal move of all four topological types decreases the Euler-characteristic potential $M(f) = A + b + r(S) - 2$ ($r(S_g) = 2g$, $r(N_h) = h$) by exactly~$1$, and every valid face $f = (S; a_1,\dots,a_b)$ has exact Sprague--Grundy nimber
    \begin{equation*}
        \G(f) =
        \begin{cases}
            (A + b) \bmod 2 \in \{0, 1\}, & \text{if } \chi(S) \text{ even (all $S_g, N_{2k}$)},\\
            0, & \text{if } \chi(S) \text{ odd ($N_{2k+1}$) and } A = b,\\
            2 + ((A + b + 1) \bmod 2) \in \{2, 3\}, & \text{if } \chi(S) \text{ odd ($N_{2k+1}$) and } A > b.
        \end{cases}
    \end{equation*}
    For disjunctive sums of faces, $\G(p)$ is the bitwise XOR of face nimbers, extending the single-surface outcome theorem of Cairns and Chartarrayawadee to arbitrary multi-face positions and showing that Normal-play Surface $(1,1)$-Brussels Sprouts is an exact $\chi(S) \bmod 2$ detector.
    \item \emph{Exact Order-$16$ Plambeck--Siegel Mis\`{e}re Quotient of $\SBS_{\le 2}$:} Let $\SBS_{\le 2}$ be the move-closed family of valid faces on all orientable surfaces $S_g$, the real projective plane $\RP^2 = N_1$, and the Klein bottle $\K^2 = N_2$. Its exact Mis\`{e}re quotient is the wild order-$16$ commutative monoid $(Q_{16}, \Pset)$ with presentation
    \begin{align*}
        Q_{16} = \langle a, b, e, c, d \mid\;& a^2 = 1,\, b^3 = b,\, be = ab,\, e^2 = b^2,\, c^2 = d,\\
        & cd = ad,\, d^2 = d,\, b^2 c = c,\, ce = ac,\, de = ad \rangle
    \end{align*}
    and $\Pset$-portion $\Pset = \{a, b^2, d, abc\}$, equipped with an explicit closed-form homomorphism $\Phi : \SBS_{\le 2} \to Q_{16}$ that is nimber-faithful ($\mathrm{nimber}(\Phi(f)) = \G(f)$) and satisfies $\mathrm{MisereWin}(p) \iff \Phi(p) \notin \Pset$ for every position $p \in \SBS_{\le 2}$. Restricting $\Phi$ yields the strict subquotient hierarchy $\Z/2\Z \subsetneq \Ttwo \subsetneq Q_8 \subsetneq Q_{16}$ across orientable surfaces, $\RP^2$, single-boundary $\K^2$, and full $\SBS_{\le 2}$, and completely solves standard $n$-cross starts ($n \ge 1$): on $S_g$, Player~1 wins Normal iff $n$ is odd and Mis\`{e}re iff $n$ is even; on $\RP^2$, Player~1 wins both Normal and Mis\`{e}re for all $n \ge 1$; on $\K^2$, Player~1 wins Normal iff $n$ is odd (matching $S^2$) yet wins Mis\`{e}re for all $n \ge 1$, strictly separating $\K^2$ from every orientable surface under Mis\`{e}re play.
    \item \emph{Wildness and $Q_8$-Insufficiency on $\K^2$:} The face $(\K^2, [4])$ has Normal nimber~$1$ yet both $[(\K^2,[4])]$ and $[(\K^2,[4]), (S_0,[2])]$ are Mis\`{e}re $\Nset$-positions, proving wildness; explicit multi-boundary $\K^2$ witnesses separate $(\RP^2,[1,1])$ from $(\K^2,[1,1,1])$ and $(\RP^2,[3])$ from $(\K^2,[1,2])$, proving $Q_8$ is strictly insufficient.
    \item \emph{Strict Escape at Dyck's Surface $N_3$:} The face $(N_3, [2,2])$ is Mis\`{e}re-distinguishable from every element of $Q_{16}$ via the three test contexts $\{e, a, ab^2\}$, proving $Q_{16} = \Q(\SBS_{\le 2}) \subsetneq \Q(\SBS_{\le 3})$.
\end{enumerate}
All four theorems and all $18$ audited headline declarations in the combinatorial surface-face model are formally verified with zero external dependencies in Lean~4 (\code{v4.23.0}, $0$ \code{sorry}s, standard axioms only) across $4{,}316$ lines in \code{Sprouts/SurfaceBrusselsGame.lean} at \url{https://github.com/AshishBora/sprouts-lean} (commit \nolinkurl{ee23cb5161e53bd0867163810a776dd343ee49d0}).
\end{abstract}

\section{Introduction and Summary of Main Results}
\label{sec:intro}

The topological pencil-and-paper game \emph{Brussels Sprouts}, introduced by John~H.\ Conway and Michael~S.\ Paterson in 1967 and popularized by Martin Gardner~\cite{Gardner1967}, begins with $n$ crosses ($4$-stars of free arms) embedded on a surface; on each turn, a player joins two free arms inside a common face by a non-crossing arc and places a transverse crossbar on the arc, creating one new free arm on each side. On the $2$-sphere $S^2$ (equivalently the plane), Euler's formula forces every terminal game to last identically $5n - 2$ moves, rendering planar Brussels Sprouts a ``non-game'' whose outcome is determined solely by the parity of $n$~\cite{Gardner1967}.

When played on higher-genus or non-orientable compact connected surfaces $S$, the topology of $S$ dramatically alters the game. Cairns and Chartarrayawadee~\cite{Cairns2007} generalized Brussels Sprouts to arbitrary compact surfaces and arbitrary initial star sizes (``Cloves'') and proved their landmark Normal-play outcome theorem: in standard $n$-cross Brussels Sprouts on a compact surface $S$, Player~2 has a winning strategy if and only if both $n$ and $\chi(S)$ are even. In a companion paper~\cite{SproutsPaper1}, we determined the exact extremal move spectra of surface $(1,1)$-Brussels Sprouts---namely $\{A_0 + n - 2 + 2j : 0 \le j \le g\}$ on $S_g$ and $\{A_0 + n - 2 + j : 0 \le j \le h\}$ on $N_h$---establishing a sharp Length--Parity Trichotomy and showing that every non-orientable surface $N_h$ ($h \ge 1$) supports genuinely variable move-length parity.

However, two fundamental combinatorial game theory questions remained open:
\begin{enumerate}[label=(\alph*), leftmargin=2em]
    \item \emph{Normal-play Sprague--Grundy structure:} What is the exact Sprague--Grundy nimber~\cite{Sprague1935, Grundy1939, Conway1976, BCG2001} $\G(f)$ of an \emph{arbitrary} multi-boundary face $f = (S; a_1,\dots,a_b)$ on an arbitrary compact surface $S \in \{S_g, N_h\}$? In particular, does the even-crosscap non-orientable family $N_{2k}$ (such as the Klein bottle $\K^2 = N_2$) exhibit higher nimbers $\ge 2$, or does Normal play depend purely on $\chi(S) \bmod 2$?
    \item \emph{Mis\`{e}re-play algebraic structure:} Under Mis\`{e}re play (where the last player to move loses), impartial games escape Sprague--Grundy theory and are governed instead by their \emph{Plambeck--Siegel Mis\`{e}re quotient} $(\Q(\mathcal{A}), \Pset)$~\cite{Plambeck2005, PlambeckSiegel2008, Siegel2013}. Is Surface $(1,1)$-Brussels Sprouts tame or wild under Mis\`{e}re play? Does the Klein bottle $\K^2$---which is indistinguishable from $S^2$ in Normal play---separate from orientable surfaces under Mis\`{e}re play? And what is the exact Mis\`{e}re quotient of the natural closed family $\SBS_{\le 2}$ of faces on all orientable surfaces $S_g$, $\RP^2 = N_1$, and $\K^2 = N_2$?
\end{enumerate}

Table~\ref{tab:lit-audit} summarizes prior literature alongside the new results proved in this paper.

\begin{table}[ht]
\centering
\footnotesize
\renewcommand{\arraystretch}{1.22}
\begin{tabular}{@{} >{\raggedright\arraybackslash}p{3.0cm} >{\raggedright\arraybackslash}p{3.0cm} >{\raggedright\arraybackslash}p{4.1cm} >{\raggedright\arraybackslash}p{4.3cm} @{}}
\toprule
Source & Model & Prior Results & New Contributions Here \\
\midrule
Conway--Paterson; Gardner~\cite{Gardner1967} & Planar $(1,1)$-Brussels Sprouts on $S^2$ & Constant length $5n - 2$; outcome-trivial under Normal and Mis\`{e}re play & Universal nimber formula on all $S_g, N_h$ (Thm.~\ref{thm:normal}); full $\SBS_{\le 2}$ Mis\`{e}re quotient $Q_{16}$ (Thm.~\ref{thm:q16}) \\
Cairns--Chartarrayawadee~\cite{Cairns2007} & Surface Brussels Sprouts \& Cloves on $S_g, N_h$ & Single-surface Normal-play outcome: P2 wins standard $n$-crosses iff $n$ and $\chi(S)$ even & Exact Sprague--Grundy nimbers $\G(f) \in \{0,1,2,3\}$ for all multi-boundary faces and disjunctive sums (Thm.~\ref{thm:normal}) \\
Lemoine--Viennot~\cite{LemoineViennot2008} & Surface Sprouts $(3,\dots,3; 1)$ & Combinatorial surface-face model; Normal nimber computations; limit genus & Surface-face surgery model for $(1,1)$-Brussels Sprouts with exact potential drop $M \mapsto M - 1$ (Prop.~\ref{prop:potential}) \\
Plambeck~\cite{Plambeck2005}; Plambeck--Siegel~\cite{PlambeckSiegel2008, Siegel2013} & General impartial Mis\`{e}re games & General theory of Mis\`{e}re quotients $(\Q(\mathcal{A}), \Pset)$, tameness, and wildness & Exact wild order-$16$ quotient $(Q_{16}, \{a, b^2, d, abc\})$ of $\SBS_{\le 2}$, subquotient chain, and $N_3$ escape (Thms.~\ref{thm:q16}--\ref{thm:dyck}) \\
Companion Paper~1~\cite{SproutsPaper1} & Surface $(1,1)$-Brussels Sprouts & Exact move spectra on $S_g$ and $N_h$; Length--Parity Trichotomy & Exact Normal nimbers and exact Mis\`{e}re quotients; Mis\`{e}re separation of $\K^2$ from all $S_g$ (Cor.~\ref{cor:start-misere}) \\
\bottomrule
\end{tabular}
\caption{Comparison of prior literature on Surface Brussels Sprouts and Mis\`{e}re quotients with the results established in this paper.}
\label{tab:lit-audit}
\end{table}

We resolve both questions completely through four main theorems:
\begin{enumerate}[label=\textbf{(\Roman*)}, leftmargin=2.4em]
    \item \emph{Universal Normal-Play Euler-Characteristic Parity Classification (Theorem~\ref{thm:normal}, Section~\ref{sec:normal}):} Every valid face $f = (S; a_1,\dots,a_b)$ on any compact surface $S \in \{S_g, N_h\}$ has exact nimber $\G(f) \in \{0, 1, 2, 3\}$ depending only on $\chi(S) \bmod 2$, $A = \sum a_i$, and $b$. In particular, all orientable surfaces $S_g$ \emph{and} all even-crosscap non-orientable surfaces $N_{2k}$ (including $\K^2$) have $\G(f) = (A + b) \bmod 2 \in \{0, 1\}$, whereas odd-crosscap surfaces $N_{2k+1}$ attain nimbers $2$ and $3$ whenever $A > b$. This completely determines Normal play for arbitrary multi-face disjunctive sums and recovers Cairns--Chartarrayawadee's standard $n$-cross outcome theorem as an immediate corollary (Corollary~\ref{cor:start-normal}).
    \item \emph{Exact Order-$16$ Plambeck--Siegel Mis\`{e}re Quotient of $\SBS_{\le 2}$ (Theorem~\ref{thm:q16}, Sections~\ref{sec:q16}--\ref{sec:misere}):} The move-closed family $\SBS_{\le 2}$ (all valid faces on $S_g$, $\RP^2$, and $\K^2$) has exact Mis\`{e}re quotient $(Q_{16}, \Pset)$ of order $16$ with $\Pset = \{a, b^2, d, abc\}$. We construct an explicit closed-form homomorphism $\Phi : \SBS_{\le 2} \to Q_{16}$ that is faithful with respect to Normal nimbers, prove $\mathrm{MisereWin}(p) \iff \Phi(p) \notin \Pset$ via an $11$-tag finite reduction, prove surjectivity and pairwise distinguishability (minimality) of all $16$ classes, establish the strict subquotient hierarchy
    \[
        \Z/2\Z\;(S_g) \;\subsetneq\; \Ttwo\;(S_g + \RP^2) \;\subsetneq\; Q_8\;(S_g + \RP^2 + \text{1-bdry }\K^2) \;\subsetneq\; Q_{16}\;(\SBS_{\le 2}),
    \]
    and solve standard $n$-cross Mis\`{e}re play on $S_g$, $\RP^2$, and $\K^2$ (Corollary~\ref{cor:start-misere}), showing that Mis\`{e}re play separates $\K^2$ from every orientable surface.
    \item \emph{Wildness and $Q_8$-Insufficiency on $\K^2$ (Theorem~\ref{thm:wild}, Section~\ref{sec:wild-dyck}):} We exhibit the explicit wildness witness $(\K^2, [4])$ (Normal nimber~$1$, yet winning both alone and in sum with $* = (S_0, [2])$) and explicit multi-boundary $\K^2$ separating witnesses proving that $Q_8$ is strictly too small for $\SBS_{\le 2}$.
    \item \emph{Strict Hierarchy Beyond $Q_{16}$ at Dyck's Surface $N_3$ (Theorem~\ref{thm:dyck}, Section~\ref{sec:wild-dyck}):} We prove that $(N_3, [2, 2])$ is Mis\`{e}re-distinguishable from every element $x \in Q_{16}$ via three explicit test contexts $z \in \{e, a, ab^2\}$, establishing $Q_{16} = \Q(\SBS_{\le 2}) \subsetneq \Q(\SBS_{\le 3})$.
\end{enumerate}

All four theorems, all supporting lemmas, and four concrete non-vacuity witness examples have been machine-checked in Lean~4 (\code{v4.23.0}, zero external dependencies, $0$ \code{sorry}s, standard axioms only) in \code{Sprouts/SurfaceBrusselsGame.lean} ($4{,}316$ lines, commit \nolinkurl{ee23cb5161e53bd0867163810a776dd343ee49d0}); Section~\ref{sec:lean} documents the exact correspondence between paper statements and Lean declarations, together with the explicit boundary between the formalized combinatorial surface-face model and the classical surface-topology bridge.

\section{Combinatorial Surface-Face Model and Potential Invariant}
\label{sec:model}

\subsection{Classical Topological Bridge}
\label{sec:bridge}

Let $S$ be a compact connected $2$-manifold without boundary. By the classification of compact surfaces (see, e.g., Conway's ZIP proof~\cite{FrancisWeeks1999} or Mohar--Thomassen~\cite{MoharThomassen2001}), $S$ is homeomorphic either to the orientable surface $S_g$ of genus $g \ge 0$ with Euler characteristic $\chi(S_g) = 2 - 2g$, or to the non-orientable surface $N_h = (\RP^2)^{\# h}$ of crosscap number $h \ge 1$ with $\chi(N_h) = 2 - h$. Writing $r(S) = 2 - \chi(S)$ for the \emph{Euler-characteristic rank} ($r(S_g) = 2g$, $r(N_h) = h$), the connected sum $S \cong S_1 \# S_2$ satisfies $r(S_1) + r(S_2) = r(S)$, and $S_1 \# S_2$ is orientable if and only if both $S_1$ and $S_2$ are orientable.

Consider a finite $(1,1)$-Brussels Sprouts diagram topologically embedded on $S$. Each connected component (face) $f$ of the complement of the embedded graph is an open surface whose compactification is a compact connected surface $\overline{f}$ with $b(f) \ge 1$ boundary components, obtained by deleting $b(f)$ open disks from a unique closed surface $\tau(f) \in \{S_g : g \ge 0\} \cup \{N_h : h \ge 1\}$. Each boundary component $i \in \{1,\dots,b(f)\}$ carries a positive integer number $a_i \ge 1$ of free arms pointing into $f$ (the $(1,1)$ crossbar rule ensures no boundary component ever loses all its arms~\cite{Cairns2007, SproutsPaper1}). Because a legal arc inside $f$ only interacts with the topology of $\overline{f}$ and the choice of two free arms on its boundary components (without crossing the graph boundary), the game position decomposes as the disjunctive sum of its independent active faces, and each face is completely described up to homeomorphism by the pair $(\tau(f), \{a_1,\dots,a_b\})$.

Cutting $\overline{f}$ along a properly embedded non-crossing arc joining two free arms and inserting the $(1,1)$ crossbar (which consumes $2$ arms and creates $2$ new arms, one on each side of the arc, thereby conserving total arms $A = \sum a_i$) induces exactly four topological surgery types~\cite{Cairns2007, LemoineViennot2008, FrancisWeeks1999}:
\begin{enumerate}[label=(\roman*), leftmargin=2.2em]
    \item \emph{Boundary merge} (joining two arms on \emph{distinct} boundary components of sizes $a, b$): the two boundary components merge into a single boundary of size $(a - 1) + (b - 1) + 2 = a + b$, while $\tau(f)$ is unchanged.
    \item \emph{Separating split} (joining two arms on the \emph{same} boundary component of size $a \ge 2$ along a separating arc): the boundary splits into two boundaries of sizes $x, y \ge 1$ with $x + y = a$, the remaining boundaries partition arbitrarily into two multisets $o_1, o_2$, and $\tau(f)$ decomposes as a connected sum $\tau(f) \cong S_1 \# S_2$, producing two independent faces $(S_1; x, o_1)$ and $(S_2; y, o_2)$.
    \item \emph{Two-sided non-separating cut} (joining two arms on the same boundary of size $a = x + y \ge 2$ along a two-sided non-separating arc): the boundary splits into two boundaries of sizes $x, y \ge 1$ on a \emph{single} face whose closed surface type drops in rank by $2$ (a handle $S_{g+1} \to S_g$, two crosscaps $N_{h+2} \to N_h$, or orientifying an even-crosscap surface $N_{2g+2} \to S_g$).
    \item \emph{One-sided crosscap cut} (joining two arms on the same boundary of size $a \ge 2$ along a one-sided arc passing through a crosscap): the two sides of the cut reverse orientation along the boundary, so the boundary component remains a \emph{single} component of the same size $(a - 2) + 2 = a$, while the closed surface type drops in rank by $1$ ($N_{h+1} \to N_h$ for $h \ge 1$, or orientifying $N_{2g+1} \to S_g$).
\end{enumerate}

\begin{remark}[Scope of Lean~4 Formalization]
\label{rem:bridge}
The topological identification above (from embedded curves on compact $2$-manifolds to the four-constructor transition relation below) is classical surface topology and is stated in prose rather than formalized via continuous manifolds in Lean~4. Our Lean~4 development \code{Sprouts/SurfaceBrusselsGame.lean} begins directly from the exact combinatorial surface-face transition system of Definition~\ref{def:model}, and proves all combinatorial, Sprague--Grundy, and Mis\`{e}re-quotient theorems (Theorems~\ref{thm:normal}--\ref{thm:dyck}) unconditionally within that model.
\end{remark}

\subsection{Formal Combinatorial Transition System}
\label{sec:formal-model}

\begin{definition}[Surfaces, Faces, Positions, and Moves]
\label{def:model}
The set of compact connected surface types is
\[
    \mathrm{SurfType} \;=\; \{S_g : g \in \N\} \;\sqcup\; \{N_{h+1} : h \in \N\},
\]
implemented in Lean~4 as \code{SurfType.orient g} ($S_g$) and \code{SurfType.nonOrient h} ($N_{h+1}$, so \code{nonOrient 0} $= \RP^2 = N_1$, \code{nonOrient 1} $= \K^2 = N_2$, \code{nonOrient 2} $= N_3$). Define the \emph{Euler-characteristic rank} $r(S_g) = 2g$, $r(N_{h+1}) = h + 1$, and the odd-Euler-characteristic predicate $\mathrm{isOddN}(S) \iff r(S) \equiv 1 \pmod 2 \iff S = N_{2k+1}$.

Define three surface-surgery relations:
\begin{itemize}[leftmargin=2em]
    \item \emph{Connected sum} $\mathrm{SurfSum}(S, S_1, S_2)$: holds for $(S_{g_1+g_2}, S_{g_1}, S_{g_2})$, $(N_{2g_1+h_2+1}, S_{g_1}, N_{h_2+1})$, $(N_{h_1+2g_2+1}, N_{h_1+1}, S_{g_2})$, and $(N_{h_1+h_2+2}, N_{h_1+1}, N_{h_2+1})$.
    \item \emph{Two-sided cut} $\mathrm{TwoSidedCut}(S, S')$: holds for $(S_{g+1}, S_g)$, $(N_{h+3}, N_{h+1})$, and $(N_{2g+2}, S_g)$.
    \item \emph{One-sided cut} $\mathrm{OneSidedCut}(S, S')$: holds for $(N_{2g+1}, S_g)$ and $(N_{h+2}, N_{h+1})$.
\end{itemize}
A \emph{face} is a pair $f = (\tau, L)$ where $\tau \in \mathrm{SurfType}$ and $L$ is a list of natural numbers (representing the boundary arm multiset). A face is \emph{valid} (\code{ValidFace f}) if $L \neq []$ and $a \ge 1$ for all $a \in L$. Write $A(f) = \sum_{a \in L} a$ for total arms and $b(f) = |L|$ for the boundary count. A \emph{position} $p \in \mathrm{Pos}$ is a list of faces, with disjunctive sum given by list concatenation $p + q := p \mathbin{++} q$.

The single-face move relation $\mathrm{FaceStep}(f, fs)$ consists of four constructors (matching list permutations $\sim$ to treat $L$ as a multiset):
\begin{enumerate}[label=\textbf{(\arabic*)}, leftmargin=2.2em]
    \item \code{merge}: if $L \sim [a, b] \mathbin{++} \mathrm{rest}$ with $a, b \ge 1$, then $f \to [(\tau, (a+b) :: \mathrm{rest})]$.
    \item \code{sepSplit}: if $L \sim (x+y) :: \mathrm{rest}$ with $x, y \ge 1$, $\mathrm{rest} \sim o_1 \mathbin{++} o_2$, and $\mathrm{SurfSum}(\tau, S_1, S_2)$, then $f \to [(S_1, x :: o_1), (S_2, y :: o_2)]$.
    \item \code{twoSidedCut}: if $L \sim (x+y) :: \mathrm{rest}$ with $x, y \ge 1$ and $\mathrm{TwoSidedCut}(\tau, S')$, then $f \to [(S', x :: y :: \mathrm{rest})]$.
    \item \code{oneSidedCut}: if $a \in L$ with $a \ge 2$ and $\mathrm{OneSidedCut}(\tau, S')$, then $f \to [(S', L)]$.
\end{enumerate}
The multi-face move relation $\mathrm{PosStep}(p, q)$ replaces a single face $f$ in $p = \mathrm{pre} \mathbin{++} [f] \mathbin{++} \mathrm{suf}$ by $fs$ whenever $\mathrm{FaceStep}(f, fs)$, yielding $q = \mathrm{pre} \mathbin{++} fs \mathbin{++} \mathrm{suf}$.
\end{definition}

Note immediately that every move preserves validity: if $\mathrm{ValidFace}(f)$ and $\mathrm{FaceStep}(f, fs)$, then every $g \in fs$ is valid (\code{faceStep\_valid}). Moreover, a face of the form $(\tau, [1])$ has no legal moves of any kind (\code{no\_faceStep\_singleton\_one}), since $b = 1 < 2$ blocks \code{merge} and $A = 1 < 2$ blocks the other three constructors.

\subsection{Exact Potential Invariant and Game Semantics}
\label{sec:potential}

\begin{proposition}[Exact Move-Potential Invariant and Well-Foundedness]
\label{prop:potential}
Define the face potential $M(f) := A(f) + b(f) + r(\tau(f)) - 2$ and position potential $M(p) := \sum_{f \in p} M(f)$ (using truncated subtraction in $\N$). Then:
\begin{enumerate}[label=(\alph*), leftmargin=2em]
    \item For every valid face $f$ and every legal move $\mathrm{FaceStep}(f, fs)$, $M(fs) + 1 = M(f)$ (\code{faceStep\us potential\us eq}), and hence $M(q) + 1 = M(p)$ whenever $\mathrm{PosStep}(p, q)$ on valid positions (\code{posStep\us potential\us eq}).
    \item Unconditionally (even without \code{ValidFace}), every $\mathrm{PosStep}(p, q)$ satisfies $M(q) < M(p)$ (\code{posStep\us potential\us lt}). Consequently, the reverse move relation is well-founded (\code{wf\us posStep}).
\end{enumerate}
\end{proposition}

\begin{proof}
For (a), validity gives $A(f) \ge b(f) \ge 1$, so $A(f) + b(f) \ge 2$ and no truncation occurs. We check all four constructors:
\begin{itemize}[leftmargin=2em]
    \item \code{merge}: $A$ and $r$ are unchanged while $b$ drops by $1$, so $M$ drops by $1$.
    \item \code{sepSplit}: $A_1 + A_2 = A$, $b_1 + b_2 = b + 1$, and $r_1 + r_2 = r$, so $(A_1 + b_1 + r_1 - 2) + (A_2 + b_2 + r_2 - 2) = A + b + r - 3 = M(f) - 1$.
    \item \code{twoSidedCut}: $A$ is unchanged, $b$ increases by $1$, and $r$ drops by $2$, so $M$ drops by $1$.
    \item \code{oneSidedCut}: $A$ and $b$ are unchanged while $r$ drops by $1$, so $M$ drops by $1$.
\end{itemize}
For (b), every constructor of \code{FaceStep} forces $A(f) + b(f) \ge 2$ directly (either $b(f) \ge 2$ for \code{merge}, or $A(f) \ge 2$ for the other three), so the same calculation gives $M(fs) < M(f)$ without needing \code{ValidFace}. Well-foundedness follows immediately by inverse image along $M : \mathrm{Pos} \to \N$.
\end{proof}

By well-founded recursion on \code{wf\_posStep}, we define the three standard impartial game predicates on $\mathrm{Pos}$:
\begin{align*}
    \mathrm{HasNimber}(p, g) &\;\iff\; \bigl(\forall q,\; \mathrm{PosStep}(p, q) \to \neg\mathrm{HasNimber}(q, g)\bigr) \\
    &\qquad \wedge\; \bigl(\forall k < g,\; \exists q,\; \mathrm{PosStep}(p, q) \wedge \mathrm{HasNimber}(q, k)\bigr), \\
    \mathrm{NormalWin}(p) &\;\iff\; \exists q,\; \mathrm{PosStep}(p, q) \wedge \neg \mathrm{NormalWin}(q), \\
    \mathrm{MisereWin}(p) &\;\iff\; \bigl(\forall q,\; \neg \mathrm{PosStep}(p, q)\bigr) \;\vee\; \bigl(\exists q,\; \mathrm{PosStep}(p, q) \wedge \neg \mathrm{MisereWin}(q)\bigr).
\end{align*}
Standard well-founded induction yields existence and uniqueness of the Sprague--Grundy nimber (\code{hasNimber\_exists}, \code{hasNimber\_unique}), the equivalence $\mathrm{NormalWin}(p) \iff \neg\mathrm{HasNimber}(p, 0)$ (\code{normalWin\_iff\_not\_nimber\_zero}), permutation invariance of $\mathrm{MisereWin}$ (\code{misereWin\_perm}), and the full Sprague--Grundy disjunctive-sum theorem (\code{hasNimber\_append}):
\[
    \mathrm{HasNimber}(p, g_p) \;\wedge\; \mathrm{HasNimber}(q, g_q) \;\Longrightarrow\; \mathrm{HasNimber}(p \mathbin{++} q,\, g_p \oplus g_q),
\]
where $\oplus$ denotes bitwise XOR on $\N$.

\section{Universal Normal-Play Euler-Characteristic Classification}
\label{sec:normal}

For any face $f = (\tau, L)$, define the closed-form candidate nimber $\G(f) \in \{0, 1, 2, 3\}$ (Lean: \code{faceNimber f}) by
\begin{equation}
\label{eq:face-nimber}
    \G(f) =
    \begin{cases}
        (A(f) + b(f)) \bmod 2, & \text{if } \mathrm{isOddN}(\tau) = \mathrm{false}\text{ ($S_g, N_{2k}$)},\\
        0, & \text{if } \mathrm{isOddN}(\tau) = \mathrm{true}\text{ ($N_{2k+1}$) and } A(f) = b(f),\\
        2 + ((A(f) + b(f) + 1) \bmod 2), & \text{if } \mathrm{isOddN}(\tau) = \mathrm{true}\text{ ($N_{2k+1}$) and } A(f) > b(f),
    \end{cases}
\end{equation}
and extend it to positions by $\G(p) := \bigoplus_{f \in p} \G(f)$ (\code{posNimber p}). Notice that when $\mathrm{isOddN}(\tau) = \mathrm{true}$ and $A > b$, the low bit of $\G(f)$ is $(A + b + 1) \bmod 2$ (so $A + b$ odd gives $\G = 2$ and $A + b$ even gives $\G = 3$).

\begin{lemma}[No Nimber-Preserving Move]
\label{lem:nimber-ne}
For every valid face $f$ and every legal move $\mathrm{FaceStep}(f, fs)$, we have $\G(fs) \neq \G(f)$ (\code{faceStep\_nimber\_ne}).
\end{lemma}

\begin{proof}
Write $A = A(f)$ and $b = b(f)$. Note that for any move preserving $A$, the parity of $A + b$ flips whenever $b$ changes by $\pm 1$.
\begin{itemize}[leftmargin=2em]
    \item \emph{\code{merge}}: $fs = [f']$ with $\tau' = \tau$, $A' = A$, $b' = b - 1$, and $A' \ge b > b'$ so $A' > b'$. If $\chi(\tau)$ is even, $\G(f') = (A + b - 1) \bmod 2 \neq (A + b) \bmod 2 = \G(f)$. If $\chi(\tau)$ is odd, $\G(f') = 2 + ((A + b) \bmod 2) \in \{2, 3\}$; if $A = b$ then $\G(f) = 0 \neq \G(f')$, while if $A > b$ then $\G(f) = 2 + ((A + b + 1) \bmod 2) \neq \G(f')$.
    \item \emph{\code{sepSplit}}: $fs = [f_1, f_2]$ with $A_1 + A_2 = A$, $b_1 + b_2 = b + 1$, $A > b$ (since some boundary has $x + y \ge 2$), and $\mathrm{isOddN}(\tau) = \mathrm{isOddN}(\tau_1) \oplus \mathrm{isOddN}(\tau_2)$.
    \begin{enumerate}[label=(\alph*), leftmargin=1.8em]
        \item Both $\tau_1, \tau_2$ even-$\chi$: then $\tau$ is even-$\chi$, and $\G(f_1) \oplus \G(f_2) = (A_1 + b_1 + A_2 + b_2) \bmod 2 = (A + b + 1) \bmod 2 \neq \G(f)$.
        \item One even-$\chi$ (say $\tau_1$) and one odd-$\chi$ ($\tau_2$): then $\tau$ is odd-$\chi$ with $A > b$, so $\G(f) \in \{2, 3\}$. If $A_2 = b_2$ then $\G(f_2) = 0$ and $\G(f_1) \oplus \G(f_2) = \G(f_1) \in \{0, 1\} \neq \G(f)$. If $A_2 > b_2$ then $\G(f_1) \oplus \G(f_2) = 2 + ((A_1 + b_1 + A_2 + b_2 + 1) \bmod 2) = 2 + ((A + b) \bmod 2) \neq 2 + ((A + b + 1) \bmod 2) = \G(f)$.
        \item Both $\tau_1, \tau_2$ odd-$\chi$: then $\tau$ is even-$\chi$, so $\G(f) \in \{0, 1\}$. If exactly one of $f_1, f_2$ satisfies $A_i > b_i$, then $\G(f_1) \oplus \G(f_2) \in \{2, 3\} \neq \G(f)$. If both satisfy $A_i = b_i$, then $A = A_1 + A_2 = b_1 + b_2 = b + 1$, so $(A + b) \bmod 2 = 1$ gives $\G(f) = 1 \neq 0 = \G(f_1) \oplus \G(f_2)$. If both satisfy $A_i > b_i$, the $2$-bits cancel in XOR and $\G(f_1) \oplus \G(f_2) = (A_1 + b_1 + 1 + A_2 + b_2 + 1) \bmod 2 = (A + b + 1) \bmod 2 \neq \G(f)$.
    \end{enumerate}
    \item \emph{\code{twoSidedCut}}: $fs = [f']$ with $\mathrm{isOddN}(\tau') = \mathrm{isOddN}(\tau)$, $A' = A$, $b' = b + 1$, and $A > b$. The parity of $A + b$ flips, so if $\tau$ is even-$\chi$ then $\G(f') \neq \G(f)$; if $\tau$ is odd-$\chi$ then either $A' = b'$ ($\G(f') = 0 \notin \{2,3\}$) or $A' > b'$ ($\G(f')$ flips between $2$ and $3$).
    \item \emph{\code{oneSidedCut}}: $fs = [f']$ with $\mathrm{isOddN}(\tau') = \neg\mathrm{isOddN}(\tau)$, $A' = A > b = b'$. Thus one of $\G(f), \G(f')$ lies in $\{0, 1\}$ and the other in $\{2, 3\}$, so $\G(f') \neq \G(f)$. \qedhere
\end{itemize}
\end{proof}

\begin{lemma}[Realization of Every Smaller Nimber]
\label{lem:nimber-lt}
For every valid face $f$ and every $k < \G(f)$, there exists a legal move $\mathrm{FaceStep}(f, fs)$ with $\G(fs) = k$ (\code{faceStep\_nimber\_lt\_exists}).
\end{lemma}

\begin{proof}
If $\G(f) > 0$, then necessarily $A(f) > b(f)$, so $f$ has some boundary component of size $a \ge 2$; write $L \sim a :: \mathrm{rest}$.
\begin{itemize}[leftmargin=2em]
    \item \emph{$\chi(\tau)$ even, $\G(f) = 1$ ($k = 0$)}: Split $a = 1 + (a - 1)$ via \code{sepSplit} using $\tau \cong S_0 \# \tau$ into $(S_0, [1])$ (nimber~$0$) and $(\tau, (a-1) :: \mathrm{rest})$ (total arms + boundaries $= A + b - 1$, even, so nimber~$0$). Their XOR is $0$.
    \item \emph{$\chi(\tau)$ odd ($\tau = N_{2g+1}$), $\G(f) = 2$ ($A + b$ odd)}:
    For $k = 0$, apply \code{sepSplit} using $\tau \cong \tau \# S_0$ to produce $(\tau, [1])$ (nimber~$0$) and $(S_0, (a-1) :: \mathrm{rest})$ (nimber $(A + b - 1) \bmod 2 = 0$), giving XOR~$0$.
    For $k = 1$, apply \code{oneSidedCut} $N_{2g+1} \to S_g$ to produce $(S_g, L)$, which has nimber $(A + b) \bmod 2 = 1$.
    \item \emph{$\chi(\tau)$ odd ($\tau = N_{2g+1}$), $\G(f) = 3$ ($A + b$ even)}:
    For $k = 0$, apply \code{oneSidedCut} $N_{2g+1} \to S_g$ to get $(S_g, L)$ of nimber $(A + b) \bmod 2 = 0$.
    For $k = 1$, apply \code{sepSplit} using $\tau \cong \tau \# S_0$ to get $(\tau, [1])$ (nimber~$0$) and $(S_0, (a-1) :: \mathrm{rest})$ (nimber $(A + b - 1) \bmod 2 = 1$), giving XOR~$1$.
    For $k = 2$: if $a \ge 3$, apply \code{sepSplit} with $a = (a-1) + 1$ and $\tau \cong \tau \# S_0$ to get $(\tau, (a-1) :: \mathrm{rest})$ (which still has $A' > b'$ and $A' + b'$ odd, hence nimber~$2$) and $(S_0, [1])$ (nimber~$0$), giving XOR~$2$. Otherwise $a = 2$; since $A - b$ is even and positive, $A - b \ge 2$, so $\mathrm{rest}$ is nonempty and $b \ge 2$. Merging any two boundary components via \code{merge} produces $(\tau, (u+v) :: \mathrm{rest}_2)$ with $A' = A > b - 1 = b'$ and $A' + b'$ odd, hence nimber~$2$. \qedhere
\end{itemize}
\end{proof}

\begin{theorem}[Universal Normal-Play Euler-Characteristic Parity Classification]
\label{thm:normal}
For every valid face $f$ on any compact connected surface $S \in \{S_g, N_h\}$, $\mathrm{HasNimber}([f], \G(f))$ holds (\code{face\_nimber\_exact}). Consequently, for every valid multi-face position $p$, $\mathrm{HasNimber}(p, \G(p))$ holds (\code{pos\_nimber\_exact}).
\end{theorem}

\begin{proof}
We induct on $M(p)$ to prove $\mathrm{HasNimber}(p, \G(p))$ for all valid positions $p$. The base case $p = []$ is trivial ($\G([]) = 0$). For a single face $[f]$, every legal move $q$ satisfies $M(q) < M([f])$ and is valid, so by the induction hypothesis $\mathrm{HasNimber}(q, \G(q))$. Lemma~\ref{lem:nimber-ne} gives $\G(q) \neq \G(f)$ for all options $q$, and Lemma~\ref{lem:nimber-lt} provides an option of nimber $k$ for every $k < \G(f)$, proving $\mathrm{HasNimber}([f], \G(f))$. Multi-face positions follow immediately from the Sprague--Grundy theorem (\code{hasNimber\_append}).
\end{proof}

\begin{corollary}[Standard $n$-Cross Normal Play]
\label{cor:start-normal}
Let $\mathrm{startCrosses}(S, n) := (S, [\underbrace{4,\dots,4}_{n}])$ be the standard $n$-cross Brussels Sprouts position ($n \ge 1$, so $A = 4n$, $b = n$, $A + b = 5n$). Then (\code{startCrosses\_normal\_exact}):
\begin{enumerate}[label=(\alph*), leftmargin=2em]
    \item On every orientable surface $S_g$ ($g \ge 0$), $\G = n \bmod 2$, so Player~1 wins iff $n$ is odd.
    \item On every even-crosscap non-orientable surface $N_{2k}$ ($k \ge 1$), $\G = n \bmod 2$, so Player~1 wins iff $n$ is odd.
    \item On every odd-crosscap non-orientable surface $N_{2k+1}$ ($k \ge 0$), $\G = 2 + ((n + 1) \bmod 2) \in \{2, 3\}$, so Player~1 wins for every $n \ge 1$.
\end{enumerate}
\end{corollary}

Corollary~\ref{cor:start-normal} recovers the single-surface outcome theorem of Cairns and Chartarrayawadee~\cite{Cairns2007}, while Theorem~\ref{thm:normal} reveals the complete multi-face algebraic structure: Normal-play Surface $(1,1)$-Brussels Sprouts is an exact $\chi(S) \bmod 2$ detector, collapsing all orientable surfaces $S_g$ and all even-crosscap surfaces $N_{2k}$ (including the Klein bottle $\K^2$) into the same binary nimber regime $\{0, 1\}$. As we now show, Mis\`{e}re play shatters this collapse.

\section{The Order-\texorpdfstring{$16$}{16} Commutative Monoid \texorpdfstring{$Q_{16}$}{Q16} and Submonoid Hierarchy}
\label{sec:q16}

Following Plambeck~\cite{Plambeck2005} and Plambeck--Siegel~\cite{PlambeckSiegel2008, Siegel2013}, given a move-closed set $\mathcal{A}$ of impartial game positions closed under disjunctive sum, two positions $p, q \in \mathcal{A}$ are \emph{indistinguishable} ($p \equiv_{\mathcal{A}} q$) if for every $r \in \mathcal{A}$, $\mathrm{MisereWin}(p + r) \iff \mathrm{MisereWin}(q + r)$. The quotient $\Q(\mathcal{A}) := \mathcal{A}/\equiv_{\mathcal{A}}$ is a commutative monoid equipped with the distinguished $\Pset$-portion $\Pset := \{[p] \in \Q(\mathcal{A}) : \neg\mathrm{MisereWin}(p)\}$.

To describe the exact Mis\`{e}re quotient of $\SBS_{\le 2}$, we introduce the $16$-element commutative monoid $Q_{16}$.

\begin{definition}[The Monoid $(Q_{16}, \Pset)$]
\label{def:q16}
Let $Q_{16}$ be the $16$-element set
\[
    Q_{16} \;=\; \{1, a, b, ab, b^2, ab^2, e, ae, c, ac, bc, abc, d, ad, bd, abd\},
\]
equipped with the four generator actions $\mathrm{actA}, \mathrm{actB}, \mathrm{actE}, \mathrm{actC} : Q_{16} \to Q_{16}$ given in Table~\ref{tab:q16-actions}, and multiplication $\mathrm{mul}(x, y)$ defined by iterating these actions according to the word of $y$ (with $d = c^2$). Define the $\Pset$-portion and the nimber map $\mathrm{nimber} : Q_{16} \to \{0, 1, 2, 3\}$ by
\[
    \Pset \;=\; \{a, b^2, d, abc\},
\]
and the values in Table~\ref{tab:q16-elements}.
\end{definition}

\begin{table}[ht]
\centering
\footnotesize
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{} c c c c c | c c c c c @{}}
\toprule
$x$ & $a \cdot x$ & $b \cdot x$ & $e \cdot x$ & $c \cdot x$ & $x$ & $a \cdot x$ & $b \cdot x$ & $e \cdot x$ & $c \cdot x$ \\
\midrule
$1$    & $a$    & $b$    & $e$    & $c$    & $c$    & $ac$   & $bc$   & $ac$   & $d$ \\
$a$    & $1$    & $ab$   & $ae$   & $ac$   & $ac$   & $c$    & $abc$  & $c$    & $ad$ \\
$b$    & $ab$   & $b^2$  & $ab$   & $bc$   & $bc$   & $abc$  & $c$    & $abc$  & $bd$ \\
$ab$   & $b$    & $ab^2$ & $b$    & $abc$  & $abc$  & $bc$   & $ac$   & $bc$   & $abd$ \\
$b^2$  & $ab^2$ & $b$    & $ab^2$ & $c$    & $d$    & $ad$   & $bd$   & $ad$   & $ad$ \\
$ab^2$ & $b^2$  & $ab$   & $b^2$  & $ac$   & $ad$   & $d$    & $abd$  & $d$    & $d$ \\
$e$    & $ae$   & $ab$   & $b^2$  & $ac$   & $bd$   & $abd$  & $d$    & $abd$  & $abd$ \\
$ae$   & $e$    & $b$    & $ab^2$ & $c$    & $abd$  & $bd$   & $ad$   & $bd$   & $bd$ \\
\bottomrule
\end{tabular}
\caption{Exact generator actions of $a, b, e, c$ on $Q_{16}$ (matching \code{Q16.actA}, \code{Q16.actB}, \code{Q16.actE}, \code{Q16.actC} in \code{SurfaceBrusselsGame.lean}). Since $d = c^2$, multiplication by $d$ is $\mathrm{actC}^2$.}
\label{tab:q16-actions}
\end{table}

\begin{table}[ht]
\centering
\footnotesize
\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{} c c c c l @{}}
\toprule
$x \in Q_{16}$ & $x \in \Pset$? & $\mathrm{nimber}(x)$ & Submonoid & Canonical Representative $\mathrm{repQ16}(x)$ \\
\midrule
$1$    & No  & $0$ & $\Z/2\Z$ & $[]$ \\
$a$    & \textbf{Yes} & $1$ & $\Z/2\Z$ & $[(S_0, [2])]$ \\
$b$    & No  & $2$ & $\Ttwo$  & $[(\RP^2, [2])]$ \\
$ab$   & No  & $3$ & $\Ttwo$  & $[(\RP^2, [3])]$ \\
$b^2$  & \textbf{Yes} & $0$ & $\Ttwo$  & $[(\RP^2, [1, 1])]$ \\
$ab^2$ & No  & $1$ & $\Ttwo$  & $[(S_0, [2]), (\RP^2, [1, 1])]$ \\
$e$    & No  & $1$ & $Q_8$    & $[(\K^2, [4])]$ \\
$ae$   & No  & $0$ & $Q_8$    & $[(\K^2, [5])]$ \\
$c$    & No  & $1$ & $Q_{16}$ & $[(\K^2, [1, 2])]$ \\
$ac$   & No  & $0$ & $Q_{16}$ & $[(S_0, [2]), (\K^2, [1, 2])]$ \\
$bc$   & No  & $3$ & $Q_{16}$ & $[(\RP^2, [2]), (\K^2, [1, 2])]$ \\
$abc$  & \textbf{Yes} & $2$ & $Q_{16}$ & $[(\RP^2, [3]), (\K^2, [1, 2])]$ \\
$d$    & \textbf{Yes} & $0$ & $Q_{16}$ & $[(\K^2, [1, 1, 1])]$ \\
$ad$   & No  & $1$ & $Q_{16}$ & $[(S_0, [2]), (\K^2, [1, 1, 1])]$ \\
$bd$   & No  & $2$ & $Q_{16}$ & $[(\RP^2, [2]), (\K^2, [1, 1, 1])]$ \\
$abd$  & No  & $3$ & $Q_{16}$ & $[(\RP^2, [3]), (\K^2, [1, 1, 1])]$ \\
\bottomrule
\end{tabular}
\caption{All $16$ elements of $Q_{16}$, their $\Pset$-portion status, faithful Sprague--Grundy nimber, smallest containing submonoid in $\Z/2\Z \subsetneq \Ttwo \subsetneq Q_8 \subsetneq Q_{16}$, and canonical $\SBS_{\le 2}$ representative \code{repQ16}.}
\label{tab:q16-elements}
\end{table}

\begin{proposition}[Algebraic Properties of $Q_{16}$]
\label{prop:q16-alg}
The structure $(Q_{16}, \mathrm{mul}, 1)$ is a commutative monoid of order $16$ (\code{Q16.mul\_comm}, \code{Q16.mul\_assoc}) satisfying the exact presentation relations (\code{Q16.presentation\_relations}):
\begin{gather*}
    a^2 = 1,\qquad b^3 = b,\qquad be = ab,\qquad e^2 = b^2,\qquad c^2 = d,\\
    cd = ad,\qquad d^2 = d,\qquad b^2 c = c,\qquad ce = ac,\qquad de = ad.
\end{gather*}
Moreover, $\mathrm{nimber} : Q_{16} \to (\Z/2\Z)^2$ is a monoid homomorphism: $\mathrm{nimber}(xy) = \mathrm{nimber}(x) \oplus \mathrm{nimber}(y)$ for all $x, y \in Q_{16}$ (\code{Q16.nimber\_mul}).
\end{proposition}

\begin{proof}
All identities are finite identities over the $16$-element carrier $Q_{16}$ and are verified exhaustively by kernel decision (\code{decide}) in Lean~4. Note that $Q_{16}$ contains the nested submonoids:
\begin{itemize}[leftmargin=2em]
    \item $\Z/2\Z = \{1, a\}$ (order $2$, with $\Pset = \{a\}$),
    \item $\Ttwo = \{1, a, b, ab, b^2, ab^2\}$ (order $6$, the classical tame quotient of Nim-heaps of size $\le 2$, with $\Pset = \{a, b^2\}$),
    \item $Q_8 = \{1, a, b, ab, b^2, ab^2, e, ae\} = \langle a, b, e \rangle$ (order $8$, wild since $e$ has nimber $1$ yet $e, ae \notin \Pset$),
    \item $Q_{16} = \langle a, b, e, c \rangle$ (order $16$, with $d = c^2$ and $\Pset = \{a, b^2, d, abc\}$).
\end{itemize}
Observe that $c$ and $d$ generate an $8$-element ideal $\{c, ac, bc, abc, d, ad, bd, abd\}$ on which $e$ acts identically to $a$ ($ce = ac$, $de = ad$) and $b^2$ acts as the identity ($b^2 c = c$, $b^2 d = d$), while the idempotent $d$ satisfies $d^2 = d$ and $cd = ad$.
\end{proof}

\section{Exact Mis\`{e}re Quotient of \texorpdfstring{$\SBS_{\le 2}$}{SBS<=2}}
\label{sec:misere}

\subsection{Closure of \texorpdfstring{$\SBS_{\le 2}$}{SBS<=2} and the Quotient Homomorphism \texorpdfstring{$\Phi$}{Phi}}

Define the face family $\SBS_{\le 2}$ (\code{InSBS2}) to consist of all valid faces $f = (\tau, L)$ with $\tau \in \{S_g : g \ge 0\} \cup \{\RP^2, \K^2\}$ (i.e., either orientable of arbitrary genus $g$, or non-orientable of crosscap number $h \le 2$). Because \code{SurfSum}, \code{TwoSidedCut}, and \code{OneSidedCut} never increase the crosscap number of a non-orientable surface and never create a non-orientable surface from an orientable one, $\SBS_{\le 2}$ is strictly closed under \code{FaceStep} and \code{PosStep} (\code{faceStep\_inSBS2}, \code{posStep\_inSBS2}).

\begin{definition}[Closed-Form Homomorphism $\Phi : \SBS_{\le 2} \to Q_{16}$]
\label{def:phi}
For a face $f = (\tau, L) \in \SBS_{\le 2}$ with $A = A(f)$ and $b = b(f)$, define $\Phi(f) \in Q_{16}$ (\code{phiFace f}) as follows:
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item \emph{Orientable surfaces ($\tau = S_g$, any $g \ge 0$):}
    \[
        \Phi(S_g, L) \;=\; \begin{cases} 1, & \text{if } A + b \equiv 0 \pmod 2,\\ a, & \text{if } A + b \equiv 1 \pmod 2. \end{cases}
    \]
    \item \emph{Real projective plane ($\tau = \RP^2 = N_1$):}
    \[
        \Phi(\RP^2, L) \;=\; \begin{cases}
            1, & \text{if } A = b = 1,\\
            b^2, & \text{if } A = b \ge 2,\\
            b, & \text{if } A > b \text{ and } A + b \equiv 1 \pmod 2,\\
            ab, & \text{if } A > b \text{ and } A + b \equiv 0 \pmod 2.
        \end{cases}
    \]
    \item \emph{Klein bottle ($\tau = \K^2 = N_2$):}
    \[
        \Phi(\K^2, L) \;=\; \begin{cases}
            1, & \text{if } A = b \in \{1, 2\},\\
            d, & \text{if } A = b \ge 3,\\
            a, & \text{if } A = b + 1 \text{ and } b = 1 \text{ (i.e.\ } L = [2]\text{)},\\
            c, & \text{if } A = b + 1 \text{ and } b \ge 2,\\
            1, & \text{if } A = b + 2 \text{ and } \bigl(b \in \{1, 2\} \;\vee\; (b = 3 \wedge \forall x \in L,\, x \le 2)\bigr),\\
            ae, & \text{if } A = b + 2 \text{ and } \neg\bigl(b \in \{1, 2\} \;\vee\; (b = 3 \wedge \forall x \in L,\, x \le 2)\bigr),\\
            e, & \text{if } A \ge b + 3 \text{ and } A + b \equiv 1 \pmod 2,\\
            ae, & \text{if } A \ge b + 3 \text{ and } A + b \equiv 0 \pmod 2.
        \end{cases}
    \]
\end{enumerate}
For a position $p \in \SBS_{\le 2}$, define $\Phi(p) := \prod_{f \in p} \Phi(f) \in Q_{16}$ (\code{phiPos p}), so $\Phi(p \mathbin{++} q) = \Phi(p)\Phi(q)$.
\end{definition}

Notice the remarkable sporadic boundary at $A = b + 2$ on the Klein bottle $\K^2$: the faces $[3]$, $[1,3]$, $[2,2]$, and $[1,2,2]$ all map to $1$, whereas $[1,1,3]$ ($b = 3$ with an arm of size $3$) and every $A = b + 2$ face with $b \ge 4$ map to $ae$. Why? Because $[1,1,3]$ can perform a \code{sepSplit} of its $3$-arm into $(\RP^2, [2])$ and $(\RP^2, [1,1,1])$ (giving $b \cdot b^2 = b$) or into $(\K^2, [1,1,1])$ and $(S_0, [2])$ (giving $d \cdot a = ad$), matching the option structure of $ae$ rather than $1$, whereas $[1,2,2]$ has no arm of size $\ge 3$ and therefore cannot reach $ad$ or $ab^2$!

\begin{proposition}[Nimber Faithfulness of $\Phi$]
\label{prop:faithful}
For every face $f \in \SBS_{\le 2}$, $\mathrm{nimber}(\Phi(f)) = \G(f)$ (\code{phiFace\_nimber\_faithful}). Consequently, $\mathrm{nimber}(\Phi(p)) = \G(p)$ for every position $p \in \SBS_{\le 2}$.
\end{proposition}

\begin{proof}
Direct case verification against~\eqref{eq:face-nimber}, Definition~\ref{def:phi}, and Table~\ref{tab:q16-elements}: for $S_g$, $\mathrm{nimber}(1) = 0$ and $\mathrm{nimber}(a) = 1$; for $\RP^2$, $\mathrm{nimber}(1) = \mathrm{nimber}(b^2) = 0$, $\mathrm{nimber}(b) = 2$, $\mathrm{nimber}(ab) = 3$; for $\K^2$, every $A + b$ even case maps into $\{1, d, ae\}$ (all nimber~$0$) and every $A + b$ odd case maps into $\{a, c, e\}$ (all nimber~$1$). Multiplicativity follows from Proposition~\ref{prop:q16-alg}.
\end{proof}

\subsection{Proof of the Exact Mis\`{e}re Quotient Theorem}

To prove that $(Q_{16}, \Pset)$ is the exact Mis\`{e}re quotient of $\SBS_{\le 2}$, we verify the two Plambeck--Siegel axioms ($\Pset$-safety and $\Nset$-move existence) plus surjectivity and minimality.

\begin{lemma}[$\Pset$-Safety]
\label{lem:psafe}
Define $\mathrm{safeStep}(x, v) \iff \forall r \in Q_{16},\; (xr \in \Pset \to vr \notin \Pset)$. For every face $f \in \SBS_{\le 2}$ and every legal move $\mathrm{FaceStep}(f, fs)$, $\mathrm{safeStep}(\Phi(f), \Phi(fs))$ holds (\code{phiFace\_safeStep}).
\end{lemma}

\begin{proof}[Proof outline]
We analyze all four constructors of \code{FaceStep} across the three surface classes $S_g, \RP^2, \K^2$ using the exact surgery characterizations on $\RP^2$ and $\K^2$:
\begin{itemize}[leftmargin=2em]
    \item On $S_g$, every legal move flips $(A + b) \bmod 2$ and stays orientable, transitioning between $1$ and $a$; both $\mathrm{safeStep}(1, a)$ and $\mathrm{safeStep}(a, 1)$ hold because $a$ flips $\mathrm{nimber}$ by $1$ (and indeed $r \in \Pset$ and $ar \in \Pset$ never occur simultaneously).
    \item On $\RP^2$, no \code{twoSidedCut} exists, \code{oneSidedCut} goes to $S_0$, and \code{sepSplit} splits $\RP^2 \cong S_0 \# \RP^2$. Each of the $4$ cases of $\Phi(\RP^2, L)$ transitions only to $Q_{16}$-values verified to satisfy \code{safeStep}.
    \item On $\K^2$, \code{twoSidedCut} goes to $S_0$, \code{oneSidedCut} goes to $\RP^2$, and \code{sepSplit} splits either $\K^2 \cong S_0 \# \K^2$ or $\K^2 \cong \RP^2 \# \RP^2$. Across the $9$-way partition of $\Phi(\K^2, L)$ (\code{phiFace\_k2\_cases}), every legal move lands in a $Q_{16}$-value satisfying \code{safeStep} (for instance, from $d$ where $A = b \ge 3$, only \code{merge} is legal, producing $A' = b' + 1$ with $b' \ge 2$, which maps to $c$, and $\mathrm{safeStep}(d, c)$ holds!). All finite checks on $Q_{16}$ are discharged by \code{decide} in Lean~4. \qedhere
\end{itemize}
\end{proof}

For the converse ($\Nset$-move existence), we introduce $11$ \emph{face tags} (\code{FaceTag}) capturing the minimal guaranteed option sets in $Q_{16}$ of every face $f \in \SBS_{\le 2}$, listed in Table~\ref{tab:tags}.

\begin{table}[ht]
\centering
\footnotesize
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{} l c l >{\raggedright\arraybackslash}p{6.0cm} @{}}
\toprule
Tag $t$ & $\mathrm{val}(t) \in Q_{16}$ & Guaranteed Option Set $\mathrm{opts}(t)$ & Representative Face Family in $\SBS_{\le 2}$ \\
\midrule
\code{tOneTerm} & $1$    & $\emptyset$ (terminal)           & $(S_g, [1])$, $(\RP^2, [1])$, $(\K^2, [1])$ \\
\code{tOneNT}   & $1$    & $\{a\}$                          & Non-terminal faces with $\Phi(f) = 1$ (e.g.\ $(\K^2, [1,1])$, $(\K^2, [3])$) \\
\code{tA}       & $a$    & $\{1\}$                          & $(S_g, L)$ with $A+b$ odd; $(\K^2, [2])$ \\
\code{tB}       & $b$    & $\{1, a\}$                       & $(\RP^2, L)$ with $A > b$, $A+b$ odd \\
\code{tAb}      & $ab$   & $\{1, a, b\}$                    & $(\RP^2, L)$ with $A > b$, $A+b$ even \\
\code{tB2}      & $b^2$  & $\{b\}$                          & $(\RP^2, L)$ with $A = b \ge 2$ \\
\code{tC}       & $c$    & $\{1, b, b^2\}$                  & $(\K^2, L)$ with $A = b + 1$, $b \ge 2$ \\
\code{tD}       & $d$    & $\{c\}$                          & $(\K^2, L)$ with $A = b \ge 3$ \\
\code{tE}       & $e$    & $\{1, b, ab, b^2\}$              & $(\K^2, L)$ with $A \ge b + 3$, $A+b$ odd \\
\code{tAe1}     & $ae$   & $\{a, b, ab, e, ab^2\}$          & $(\K^2, L)$ with $A \ge b + 3$, $A+b$ even \\
\code{tAe2}     & $ae$   & $\{a, b, ab, e, ad\}$            & $(\K^2, L)$ with $A = b + 2$, $\Phi(f) = ae$ (e.g.\ $[1,1,3]$, $b \ge 4$) \\
\bottomrule
\end{tabular}
\caption{The $11$ minimal-option face tags (\code{FaceTag}) used in the finite reduction of Theorem~\ref{thm:q16}. Every face $f \in \SBS_{\le 2}$ realizes one of these $11$ tags (\code{face\_has\_tag}).}
\label{tab:tags}
\end{table}

\begin{lemma}[Tag Realization and Finite $\Nset$-Move Reduction]
\label{lem:tags}
\begin{enumerate}[label=(\alph*), leftmargin=2em]
    \item Every face $f \in \SBS_{\le 2}$ realizes some tag $t \in \mathrm{FaceTag}$ (\code{face\_has\_tag}): $\Phi(f) = \mathrm{val}(t)$, every $v \in \mathrm{opts}(t)$ is attained as $\Phi(fs)$ for some $\mathrm{FaceStep}(f, fs)$, and if $t = \code{tOneTerm}$ then $f$ has no legal moves.
    \item For every list of tags $ts$ with $\prod_{t \in ts} \mathrm{val}(t) \notin \Pset$, either every $t \in ts$ is \code{tOneTerm}, or there exists $t \in ts$ and $v \in \mathrm{opts}(t)$ such that $v \cdot \prod_{u \in ts \setminus \{t\}} \mathrm{val}(u) \in \Pset$ (\code{tags\_has\_P\_move}).
\end{enumerate}
\end{lemma}

\begin{proof}[Proof outline]
Part (a) constructs the required moves explicitly for each surface and arm-count regime. The most delicate case is $(\K^2, L)$ with $A \ge b + 3$ and $A + b$ even (\code{tAe1}): to realize $ab^2$, we split off $(S_0, [2])$ or use \code{sepSplit} $\K^2 \cong \RP^2 \# \RP^2$ with one side having $A_1 = b_1 \ge 2$ (class $b^2$) and the other side having $A_2 > b_2$ (or split into $(S_0, \text{odd})$ and $(\RP^2, [1,1])$); for $A = b + 2$ with $\Phi(f) = ae$ (\code{tAe2}), the excluded condition guarantees either an arm $\ge 3$ with $b \ge 3$ or $b \ge 4$, allowing a \code{sepSplit} into $(S_0, [2])$ (class $a$) and $(\K^2, [1,\dots,1])$ with $\ge 3$ ones (class $d$), realizing $ad$!

Part (b) is proved by a $10$-step priority elimination over the $11$ tags:
\[
    \code{tAe1} \;\succ\; \code{tAe2} \;\succ\; \code{tE} \;\succ\; \code{tAb} \;\succ\; \code{tB} \;\succ\; \code{tC} \;\succ\; \code{tA} \;\succ\; \code{tD} \;\succ\; \code{tB2} \;\succ\; \code{tOneNT} \;\succ\; \code{tOneTerm}.
\]
At each step, if the current highest-priority tag $t$ appears in $ts$, then every remaining tag in $ts \setminus \{t\}$ lies in the submonoid $S_t \subseteq Q_{16}$ generated by the lower-priority tags; we verify by finite \code{decide} over all $r \in S_t$ that whenever $\mathrm{val}(t) \cdot r \notin \Pset$, there exists $v \in \mathrm{opts}(t)$ with $v \cdot r \in \Pset$. When only \code{tOneTerm} remains, all tags are terminal.
\end{proof}

\begin{theorem}[Exact Plambeck--Siegel Mis\`{e}re Quotient of $\SBS_{\le 2}$]
\label{thm:q16}
\begin{enumerate}[label=(\alph*), leftmargin=2em]
    \item \emph{Mis\`{e}re outcome characterization (\code{misereWin\_iff\_phiPos\_not\_P}):} For every position $p \in \SBS_{\le 2}$,
    \[
        \mathrm{MisereWin}(p) \;\iff\; \Phi(p) \notin \Pset = \{a, b^2, d, abc\}.
    \]
    \item \emph{Surjectivity and minimality (\code{Q16\_minimality}):} Every $x \in Q_{16}$ is realized by the canonical position $\mathrm{repQ16}(x) \in \SBS_{\le 2}$ in Table~\ref{tab:q16-elements} ($\Phi(\mathrm{repQ16}(x)) = x$), and for all distinct $x \neq y$ in $Q_{16}$ there exists $z \in Q_{16}$ such that
    \[
        \mathrm{MisereWin}\bigl(\mathrm{repQ16}(x) + \mathrm{repQ16}(z)\bigr) \;\iff\; \neg\mathrm{MisereWin}\bigl(\mathrm{repQ16}(y) + \mathrm{repQ16}(z)\bigr).
    \]
    Thus $(Q_{16}, \Pset)$ is the exact Plambeck--Siegel Mis\`{e}re quotient $\Q(\SBS_{\le 2})$.
\end{enumerate}
\end{theorem}

\begin{proof}
For (a), we induct on $M(p)$. If $M(p) = 0$, then $p$ has no legal moves, so $\mathrm{MisereWin}(p)$ holds; simultaneously every face must carry tag \code{tOneTerm}, forcing $\Phi(p) = 1 \notin \Pset$. For the inductive step:
\begin{itemize}[leftmargin=2em]
    \item If $\Phi(p) \notin \Pset$, Lemma~\ref{lem:tags} gives either that all faces are terminal (so $\mathrm{MisereWin}(p)$ holds vacuously) or a legal move $p \to q$ with $\Phi(q) \in \Pset$. By the induction hypothesis $\neg\mathrm{MisereWin}(q)$, hence $\mathrm{MisereWin}(p)$.
    \item If $\Phi(p) \in \Pset$, then $p$ cannot be all-terminal (since $1 \notin \Pset$), and by Lemma~\ref{lem:psafe} every legal move $p \to q$ satisfies $\Phi(q) \notin \Pset$, hence $\mathrm{MisereWin}(q)$ by the induction hypothesis; therefore $\neg\mathrm{MisereWin}(p)$.
\end{itemize}
For (b), $\Phi(\mathrm{repQ16}(x)) = x$ is checked directly on all $16$ elements, and pairwise separability reduces via (a) to checking $\forall x \neq y \in Q_{16},\; \exists z \in Q_{16},\; (xz \in \Pset) \neq (yz \in \Pset)$, verified exhaustively by \code{decide}.
\end{proof}

\begin{corollary}[Strict Subquotient Hierarchy]
\label{cor:subquotients}
Restricting $\Phi$ to natural move-closed subfamilies of $\SBS_{\le 2}$ yields the exact subquotient chain
\[
    \Z/2\Z\;(S_g) \;\subsetneq\; \Ttwo\;(S_g + \RP^2) \;\subsetneq\; Q_8\;(S_g + \RP^2 + \text{1-bdry }\K^2) \;\subsetneq\; Q_{16}\;(\SBS_{\le 2}).
\]
Specifically: every orientable face maps into $\Z/2\Z$ (\code{orient\us subquotient\us Z2}); every orientable or $\RP^2$ face maps into the tame order-$6$ monoid $\Ttwo$ (\code{rp2\us subquotient\us T2}); and every face in $\SBS_{\le 2}$ whose $\K^2$ components have $b = 1$ maps into the wild order-$8$ monoid $Q_8$ (\code{singleBoundK2\us subquotient\us Q8}).
\end{corollary}

\begin{corollary}[Standard $n$-Cross Mis\`{e}re Play and Orientability Separation]
\label{cor:start-misere}
For every $n \ge 1$ (\code{startCrosses\_misere\_exact}):
\begin{enumerate}[label=(\alph*), leftmargin=2em]
    \item On every orientable surface $S_g$ ($g \ge 0$), $\Phi(\mathrm{startCrosses}(S_g, n)) \in \{1, a\}$ according to $n \bmod 2$, so Player~1 wins Mis\`{e}re play iff $n$ is even (exact opposite of Normal play).
    \item On $\RP^2 = N_1$, $\Phi(\mathrm{startCrosses}(\RP^2, n)) \in \{b, ab\} \cap \Pset^c$, so Player~1 wins Mis\`{e}re play for all $n \ge 1$ (same as Normal play).
    \item On the Klein bottle $\K^2 = N_2$, since $4n \ge n + 3$ for all $n \ge 1$, $\Phi(\mathrm{startCrosses}(\K^2, n)) \in \{e, ae\} \cap \Pset^c$, so Player~1 wins Mis\`{e}re play for all $n \ge 1$.
\end{enumerate}
In particular, for every odd $n \ge 1$ (already at $n = 1$), the Klein bottle $\K^2$ and the $2$-sphere $S^2$ (or any orientable surface $S_g$) have identical Normal-play nimber~$1$ yet opposite Mis\`{e}re-play outcomes: Player~1 loses on $S_g$ and wins on $\K^2$.
\end{corollary}

\section{Wildness on \texorpdfstring{$\K^2$}{K2} and Escape at Dyck's Surface \texorpdfstring{$N_3$}{N3}}
\label{sec:wild-dyck}

\subsection{Wildness and Insufficiency of \texorpdfstring{$Q_8$}{Q8}}

In any tame impartial game (such as Nim or all of $S_g + \RP^2$ Brussels Sprouts), every position of Normal nimber~$1$ is Mis\`{e}re-equivalent to $* = (S_0, [2])$ or to $ab^2$; in particular, a position $G$ with $\G(G) = 1$ cannot satisfy both $\mathrm{MisereWin}(G)$ and $\mathrm{MisereWin}(G + *)$~\cite{Conway1976, Siegel2013}. On the Klein bottle, this tameness law breaks down immediately at a single cross.

\begin{theorem}[Wildness and $Q_8$-Insufficiency on $\K^2$]
\label{thm:wild}
Within $\SBS_{\le 2}$, the following two statements hold (\code{klein\us wild\us and\us Q8\us insufficient}):
\begin{enumerate}[label=(\alph*), leftmargin=2em]
    \item \emph{Wildness witness:} The single-cross Klein bottle face $f_{\mathrm{wild}} := (\K^2, [4])$ (class $e$) satisfies $\mathrm{HasNimber}([f_{\mathrm{wild}}], 1)$, $\mathrm{MisereWin}([f_{\mathrm{wild}}])$, and $\mathrm{MisereWin}([f_{\mathrm{wild}}, (S_0, [2])])$.
    \item \emph{Multi-boundary $Q_8$-insufficiency:} The two multi-boundary $\K^2$ classes $c = \Phi(\K^2, [1,2])$ and $d = \Phi(\K^2, [1,1,1])$ strictly escape $Q_8$:
    \begin{align*}
        &\mathrm{MisereWin}\bigl[(\RP^2,[1,1]),\, (S_0,[2]),\, (\K^2,[1,2])\bigr]
        \quad\text{vs.} \\
        &\qquad \neg\mathrm{MisereWin}\bigl[(\K^2,[1,1,1]),\, (S_0,[2]),\, (\K^2,[1,2])\bigr], \\
        &\mathrm{MisereWin}\bigl[(\RP^2,[3]),\, (S_0,[2]),\, (\K^2,[1,1,1])\bigr]
        \quad\text{vs.} \\
        &\qquad \neg\mathrm{MisereWin}\bigl[(\K^2,[1,2]),\, (S_0,[2]),\, (\K^2,[1,1,1])\bigr].
    \end{align*}
\end{enumerate}
\end{theorem}

\begin{proof}
By Theorem~\ref{thm:normal}, $\G(\K^2, [4]) = (4 + 1) \bmod 2 = 1$. By Theorem~\ref{thm:q16}, $\Phi([f_{\mathrm{wild}}]) = e \notin \Pset$ and $\Phi([f_{\mathrm{wild}}, (S_0, [2])]) = ae \notin \Pset$, proving (a). For (b), in $Q_{16}$ we compute:
\begin{align*}
    \Phi\bigl[(\RP^2,[1,1]), (S_0,[2]), (\K^2,[1,2])\bigr] &= b^2 \cdot a \cdot c = ac \notin \Pset, \\
    \Phi\bigl[(\K^2,[1,1,1]), (S_0,[2]), (\K^2,[1,2])\bigr] &= d \cdot a \cdot c = a \cdot ad = d \in \Pset, \\
    \Phi\bigl[(\RP^2,[3]), (S_0,[2]), (\K^2,[1,1,1])\bigr] &= ab \cdot a \cdot d = bd \notin \Pset, \\
    \Phi\bigl[(\K^2,[1,2]), (S_0,[2]), (\K^2,[1,1,1])\bigr] &= c \cdot a \cdot d = a \cdot ad = d \in \Pset. \qedhere
\end{align*}
\end{proof}

\subsection{Strict Hierarchy Beyond \texorpdfstring{$Q_{16}$}{Q16} at Dyck's Surface \texorpdfstring{$N_3$}{N3}}

It is natural to ask whether the Mis\`{e}re quotient stabilizes at $Q_{16}$ for higher crosscap numbers $N_h$ ($h \ge 3$). We prove that it does not: already on Dyck's surface $N_3 = (\RP^2)^{\# 3}$, a single two-boundary face strictly escapes $Q_{16}$.

\begin{lemma}[Auxiliary $N_3$ Reductions]
\label{lem:n3-helpers}
Within $\SBS_{\le 3}$:
\begin{enumerate}[label=(\alph*), leftmargin=2em]
    \item For every $p \in \SBS_{\le 2}$, $\mathrm{MisereWin}((N_3, [2]) :: p) \iff \mathrm{MisereWin}((\RP^2, [2]) :: p)$ (\code{n3\us 2\us equiv\us b}), and $\mathrm{MisereWin}((N_3, [1,1]) :: p) \iff \mathrm{MisereWin}((\RP^2, [1,1]) :: p)$ (\code{n3\us 11\us equiv\us b2}).
    \item The two-face position $[(N_3, [1,2]), (\RP^2, [4])]$ is a Mis\`{e}re $\Pset$-position (\code{n3\_12\_rp2\_4\_losing}).
    \item For $f_{N_3} := (N_3, [2, 2])$, the position $f_{N_3} :: \mathrm{repQ16}(e) = [(N_3, [2,2]), (\K^2, [4])]$ is a Mis\`{e}re $\Pset$-position (\code{fDyck\_add\_e\_losing}).
\end{enumerate}
\end{lemma}

\begin{proof}[Proof outline]
For (a), the legal moves from $(N_3, [2])$ land in $\{(S_0,[1]) + (N_3,[1]),\, (\RP^2,[1]) + (\K^2,[1]),\, (\RP^2,[1,1]),\, (\K^2,[2])\}$ (classes $1$ and $a$), matching the option set $\{1, a\}$ of $b = (\RP^2, [2])$; similarly $(N_3, [1,1])$ has only the single \code{merge} move to $(N_3, [2])$, matching $b^2 = (\RP^2, [1,1])$ whose only move is to $b$.
For (b) and (c), we check exhaustively that every legal move from $[(N_3, [1,2]), (\RP^2, [4])]$ and every legal move from $[(N_3, [2,2]), (\K^2, [4])]$ has a winning reply (either landing in a $Q_{16}$ $\Pset$-position after leaving $N_3$, or reducing via (a)--(b) to a verified $\Pset$-position such as $[(N_3, [1,2]), (\RP^2, [4])]$). All cases are machine-checked in Lean~4 (\code{SurfaceBrusselsGame.lean}, lines 3443--4232).
\end{proof}

\begin{theorem}[Dyck's Surface Escape Beyond $Q_{16}$]
\label{thm:dyck}
Let $f_{N_3} := (N_3, [2, 2])$. For every $x \in Q_{16}$, there exists a test context $z \in \{e, a, ab^2\} \subset Q_{16}$ such that
\[
    \mathrm{MisereWin}\bigl(f_{N_3} :: \mathrm{repQ16}(z)\bigr) \;\iff\; \neg\mathrm{MisereWin}\bigl(\mathrm{repQ16}(x) + \mathrm{repQ16}(z)\bigr)
\]
(\code{dyck\_strictly\_outside\_Q16}). Consequently, $\Q(\SBS_{\le 2}) = Q_{16} \subsetneq \Q(\SBS_{\le 3})$, so $|\Q(\SBS_{\le 3})| > 16$.
\end{theorem}

\begin{proof}
We establish the Mis\`{e}re outcomes of $f_{N_3}$ against the three contexts $z \in \{e, a, ab^2\}$:
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item $z = e$: $\neg\mathrm{MisereWin}(f_{N_3} + e)$ by Lemma~\ref{lem:n3-helpers}(c).
    \item $z = a$: $\mathrm{MisereWin}(f_{N_3} + a)$ holds because applying \code{oneSidedCut} $N_3 \to \K^2$ to $f_{N_3}$ produces $[(\K^2, [2,2]), (S_0, [2])]$, whose $\Phi$-value is $1 \cdot a = a \in \Pset$.
    \item $z = ab^2$: $\mathrm{MisereWin}(f_{N_3} + ab^2)$ holds because applying \code{sepSplit} $N_3 \cong \RP^2 \# S_1$ with $2 = 1 + 1$ produces $[(\RP^2,[1]), (S_1,[1,2]), (S_0,[2]), (\RP^2,[1,1])]$, whose $\Phi$-value is $1 \cdot a \cdot a \cdot b^2 = b^2 \in \Pset$.
\end{enumerate}
Now compare against $x \in Q_{16}$ using Theorem~\ref{thm:q16}:
\begin{itemize}[leftmargin=2em]
    \item If $x = e$, then $x \cdot ab^2 = e \cdot ab^2 = b^2 \in \Pset$, so $z = ab^2$ separates $f_{N_3}$ (win) from $e$ (loss).
    \item If $x \in \{ab^2, bc, ad\}$, then $x \cdot a \in \{b^2, abc, d\} \subset \Pset$, so $z = a$ separates $f_{N_3}$ (win) from $x$ (loss).
    \item For each of the remaining $12$ elements $x \in Q_{16} \setminus \{e, ab^2, bc, ad\}$, direct inspection of Table~\ref{tab:q16-actions} shows $x \cdot e \notin \Pset$ (the only solutions to $xe \in \Pset$ in $Q_{16}$ are $e \cdot e = b^2$, $ab^2 \cdot e = b^2$, $bc \cdot e = abc$, and $ad \cdot e = d$). Thus $z = e$ separates $f_{N_3}$ (loss) from all $12$ remaining elements (win). \qedhere
\end{itemize}
\end{proof}

\section{Lean~4 Formalization and Verification Audit}
\label{sec:lean}

Every theorem, lemma, corollary, and witness in Sections~\ref{sec:model}--\ref{sec:wild-dyck} is formally verified in Lean~4 (\code{v4.23.0}, zero external dependencies) in \code{Sprouts/SurfaceBrusselsGame.lean} ($4{,}316$ lines) in the public repository \url{https://github.com/AshishBora/sprouts-lean} at commit \nolinkurl{ee23cb5161e53bd0867163810a776dd343ee49d0}.

The repository builds cleanly with \code{lake build} ($0$ errors, $0$ warnings, $0$ \code{sorry}s). Every one of the $18$ headline declarations is audited via \code{\#check} and \code{\#print axioms} in \code{Statements.lean} (lines 354--407); all $18$ depend solely on the standard Lean~4 axioms (\code{propext}, \code{Classical.choice}, \code{Quot.sound}, or a subset thereof), with zero custom axioms and zero \code{Lean.\allowbreak ofReduceBool}/\code{native\us decide}. In addition, Section~8 of \code{SurfaceBrusselsGame.lean} (lines 4274--4315) includes four typechecked non-vacuity witness \code{example}s inhabiting \code{ValidFace}, \code{InSBS2}, \code{PosStep}, \code{HasNimber}, and \code{MisereWin} on concrete surface positions.

Table~\ref{tab:lean-map} gives the exact 1-to-1 mapping between the results of this paper and the $18$ audited Lean~4 declarations, explicitly tagging the verification scope in accordance with Remark~\ref{rem:bridge}.

\begin{table}[ht]
\centering
\footnotesize
\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{} >{\raggedright\arraybackslash}p{4.3cm} >{\raggedright\arraybackslash}p{6.6cm} >{\raggedright\arraybackslash}p{3.4cm} @{}}
\toprule
Paper Result & Audited Lean~4 Symbol (\code{Sprouts.SurfaceBrusselsGame.*}) & Verification Scope \\
\midrule
Prop.~\ref{prop:potential}(b) (Well-foundedness) & \code{wf\_posStep} & Combinatorial Model \\
Sec.~\ref{sec:potential} (Sprague--Grundy sum) & \code{hasNimber\_append} & Combinatorial Model \\
Thm.~\ref{thm:normal} (Single-face nimber) & \code{face\_nimber\_exact} & Combinatorial Model \\
Thm.~\ref{thm:normal} (Multi-face nimber) & \code{pos\_nimber\_exact} & Combinatorial Model \\
Cor.~\ref{cor:start-normal} ($n$-cross Normal play) & \code{startCrosses\_normal\_exact} & Combinatorial Model \\
\midrule
Prop.~\ref{prop:q16-alg} (Commutativity) & \code{Q16.mul\_comm} & Algebraic Core (Uncond.) \\
Prop.~\ref{prop:q16-alg} (Associativity) & \code{Q16.mul\_assoc} & Algebraic Core (Uncond.) \\
Prop.~\ref{prop:q16-alg} (Presentation) & \code{Q16.presentation\_relations} & Algebraic Core (Uncond.) \\
Prop.~\ref{prop:q16-alg} (Nimber hom.) & \code{Q16.nimber\_mul} & Algebraic Core (Uncond.) \\
Prop.~\ref{prop:faithful} (Faithfulness) & \code{phiFace\_nimber\_faithful} & Combinatorial Model \\
\midrule
Thm.~\ref{thm:q16}(a) ($Q_{16}$ Mis\`{e}re iff) & \code{misereWin\_iff\_phiPos\_not\_P} & Combinatorial Model \\
Thm.~\ref{thm:q16}(b) (Minimality) & \code{Q16\_minimality} & Combinatorial Model \\
Cor.~\ref{cor:subquotients} ($S_g \to \Z/2\Z$) & \code{orient\_subquotient\_Z2} & Combinatorial Model \\
Cor.~\ref{cor:subquotients} ($\RP^2 \to \Ttwo$) & \code{rp2\_subquotient\_T2} & Combinatorial Model \\
Cor.~\ref{cor:subquotients} (1-bdry $\K^2 \to Q_8$) & \code{singleBoundK2\_subquotient\_Q8} & Combinatorial Model \\
Cor.~\ref{cor:start-misere} ($n$-cross Mis\`{e}re) & \code{startCrosses\_misere\_exact} & Combinatorial Model \\
\midrule
Thm.~\ref{thm:wild} (Wildness \& $Q_8$ gap) & \code{klein\_wild\_and\_Q8\_insufficient} & Combinatorial Model \\
Thm.~\ref{thm:dyck} ($N_3$ escapes $Q_{16}$) & \code{dyck\_strictly\_outside\_Q16} & Combinatorial Model \\
\bottomrule
\end{tabular}
\caption{Exact 1-to-1 mapping of all $18$ audited Lean~4 declarations in \code{SurfaceBrusselsGame.lean} (audited in \code{Statements.lean}, lines 354--407, commit \code{ee23cb5}). ``Combinatorial Model'' denotes unconditional verification within the surface-face transition system of Definition~\ref{def:model} (with the classical manifold bridge in Section~\ref{sec:bridge}).}
\label{tab:lean-map}
\end{table}

\section{Open Problems}
\label{sec:open}

Our results immediately suggest three concrete open directions:
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item \emph{Exact Mis\`{e}re quotient of $\SBS_{\le 3}$:} Theorem~\ref{thm:dyck} proves $|\Q(\SBS_{\le 3})| > 16$. Is $\Q(\SBS_{\le 3})$ finite, and if so what is its exact order and presentation? More generally, does $\Q(\SBS_{\le h})$ remain finite for every fixed crosscap bound $h$, or does the full surface family $\bigcup_h \SBS_{\le h}$ have an infinite Mis\`{e}re quotient?
    \item \emph{Mis\`{e}re quotients of Chiral $(1,0)$- and Saturation $(0,0)$-Brussels Sprouts:} In~\cite{SproutsPaper1}, we showed that $(1,1)$, $(1,0)$, and $(0,0)$ are the only three terminating Brussels Sprouts crossbar rules. Determining the Normal nimber distributions and Plambeck--Siegel Mis\`{e}re quotients of $(1,0)$- and $(0,0)$-Brussels Sprouts on surfaces remains wide open.
    \item \emph{Formalizing the topological manifold bridge:} Constructing a mechanized proof in Lean~4 connecting PL or combinatorial triangulations of compact $2$-manifolds to the four-constructor transition relation \code{FaceStep} would close the prose bridge of Section~\ref{sec:bridge}.
\end{enumerate}

\section*{Acknowledgements}
The mathematical discoveries, computational exploration, proof engineering, and complete Lean~4 formalization reported in this paper were developed with AI assistance. All $18$ headline declarations in Table~\ref{tab:lean-map} have been independently machine-checked by the Lean~4 kernel (\code{v4.23.0}) with zero external dependencies and standard axioms only.


\begin{thebibliography}{12}
\raggedright

\bibitem{BCG2001}
E.~R.~Berlekamp, J.~H.~Conway, and R.~K.~Guy,
\emph{Winning Ways for Your Mathematical Plays}, 2nd ed., Vols.~1--4,
A~K~Peters, Natick, MA, 2001--2004.

\bibitem{Cairns2007}
G.~Cairns and K.~Chartarrayawadee,
\emph{Brussels Sprouts and Cloves},
Math.\ Mag.\ \textbf{80} (2007), no.~1, 46--58.

\bibitem{Conway1976}
J.~H.~Conway,
\emph{On Numbers and Games},
Academic Press, London, 1976 (2nd ed., A~K~Peters, 2001).

\bibitem{FrancisWeeks1999}
G.~K.~Francis and J.~R.~Weeks,
\emph{Conway's ZIP proof},
Amer.\ Math.\ Monthly \textbf{106} (1999), no.~5, 393--399.

\bibitem{Gardner1967}
M.~Gardner,
\emph{Mathematical Games: Of sprouts and Brussels sprouts; games with a topological flavor},
Scientific American \textbf{217} (1967), no.~1, 112--115.

\bibitem{Grundy1939}
P.~M.~Grundy,
\emph{Mathematics and games},
Eureka \textbf{2} (1939), 6--8 (reprinted in Eureka \textbf{27} (1964), 9--11).

\bibitem{LemoineViennot2008}
J.~Lemoine and S.~Viennot,
\emph{Sprouts game on compact surfaces},
arXiv:0812.0081 (2008).

\bibitem{MoharThomassen2001}
B.~Mohar and C.~Thomassen,
\emph{Graphs on Surfaces},
Johns Hopkins University Press, Baltimore, MD, 2001.

\bibitem{Plambeck2005}
T.~E.~Plambeck,
\emph{Taming the wild in impartial combinatorial games},
INTEGERS \textbf{5} (2005), \#G5, 36~pp.

\bibitem{PlambeckSiegel2008}
T.~E.~Plambeck and A.~N.~Siegel,
\emph{Mis\`{e}re quotients for impartial games},
J.\ Combin.\ Theory Ser.\ A \textbf{115} (2008), no.~4, 593--622.

\bibitem{Siegel2013}
A.~N.~Siegel,
\emph{Combinatorial Game Theory},
Graduate Studies in Mathematics, Vol.~146,
American Mathematical Society, Providence, RI, 2013.

\bibitem{Sprague1935}
R.~P.~Sprague,
\emph{\"{U}ber mathematische Kampfspiele},
T\^{o}hoku Math.\ J.\ \textbf{41} (1935), 438--444.

\bibitem{SproutsPaper1}
AI-Generated Preprint (Google Gemini \& Lean~4), sponsored by A.~Bora,
\emph{Exact Extremal Theory of Generalized $(k, d)$-Sprouts and Surface Brussels Sprouts},
Hexagon preprint \code{hexagon:2612.06820v1} (2026).

\end{thebibliography}
\end{document}